\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\hypersetup{pdftitle={Calibrated simultaneous mergers of three Jordan blocks under the Aluthge transform},pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 1; 29 October 2026},pdfkeywords={Aluthge transform, Jordan blocks, simultaneous crossover, weak links}}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\DeclareMathOperator{\up}{up}
\DeclareMathOperator{\diag}{diag}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\numberwithin{equation}{section}
\PaperTitle{Calibrated simultaneous mergers of three Jordan blocks under the Aluthge transform}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{29 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Three fixed Jordan blocks are joined by two positive links tending to zero.
We give a candidate joint limit for ordinary half Aluthge iteration when the
two initial crossover exponents coincide. For block sizes $p,q,r$ and links
$a\eps^\alpha,b\eps^\beta$, the balance relation is
$\kappa=4\alpha/(p+q)=4\beta/(q+r)$. At times
$m=\lfloor x\eps^{-\kappa}\rfloor$, the rescaled triangular representative
converges on compact positive $x$ windows to a positive bidiagonal cubic-flow
profile with entrances $aC_{p,q}$ and $bC_{q,r}$, where
$C_{u,v}=[2^{u+v-2}(u-1)!(v-1)!]^{-1/2}$.
The profile retains one shape parameter after time translation. A graded
ancient-uniqueness argument selects it from full triangular trajectories,
including cases in which an outer rectangular mode has a larger linear
growth rate than either joining mode. The constants are calibrated after
every fixed discrete prefix, and a uniform comparison transfers the cubic
passage to the discrete iteration.
\end{abstract}
\PaperAssuranceStatus{Under AIM-R v2.6 Accepted, Theorem~\ref{thm:main}
has candidate status. A complete proposed analytical argument and its exact
imported basis are supplied; the established-status verification threshold
has not been met. Substantive ChatGPT and Claude reviews and a prospective
AI exposition assessment are recorded; the affected editorial changes are
checked. Dimensions, positive coefficients and powers are fixed.}

\section{Introduction}

For an invertible matrix $T=U|T|$, its ordinary half Aluthge transform is
\[
 \Delta(T)=|T|^{1/2}U|T|^{1/2}=|T|^{1/2}T|T|^{-1/2}.
\]
The convergence of its iterates for each fixed matrix is known
\cite{APS}. A different question arises when small entries connect several
Jordan blocks: how do the blocks join on time scales diverging as those
entries vanish? The calibrated one-link analysis \cite{OneLink} identifies
the scale and entrance constant for two blocks. With three blocks, strictly
ordered initial scales lead to sequential mergers \cite{Separated}. That
result fixes a positive ordering gap and does not give its limit at equality.
The present paper treats the balanced equality case directly.

The two links share the middle block, so their finite crossover profiles
cannot be obtained by putting two one-link solutions side by side. Both
entrances survive at one scale and interact. A further difficulty concerns
the full triangular matrix: its outer rectangle can have a larger linear
growth rate than either adjacent rectangle. For example, at $(p,q,r)=(2,1,2)$
these rates are $1$ and $3/4,3/4$. The actual outer seed, however, is mixed
in the two weak parameters. The decisive gap is the difference between the
sum of the adjacent rates and the outer rate, namely $q/2>0$.

The independent-entry bootstrap from the sequential-merger analysis
\cite[Section 5]{Separated} controls this product order before passage.
We retain that argument explicitly below, then prove the simultaneous
ancient selection with both calibrated entrances surviving. The selected limit is constructed
in the invariant positive bidiagonal subspace. There the squared links obey
a symmetric Lotka--Volterra system, whose log-ratio contraction gives
uniqueness from limit-only entrance data. Both entrance constants come from
exact discrete and continuous telescoping at a fixed prefix. The uniform
same-gauge comparison of \cite{OneLink}, in its bounded-family form explained
in \cite{Separated}, then transfers the result to discrete iteration.

The cubic-flow geometry and nilpotent block profiles belong to a broader
moment-map setting \cite{SV,GRS}. Continuous analogues of Aluthge iteration
are also studied in \cite{Izumi}. In particular, shrinking-transform-parameter
approximation on compact physical times in \cite[Proposition A.1]{Izumi}
is different from the fixed-half, diverging-time limit considered here.
The inverse-transform analysis \cite{AL} supplies further context, but the
claim here concerns forward ordinary half iteration. We claim neither a new
general matrix convergence theorem nor a new general Lotka--Volterra stability
principle. The contribution is the calibrated simultaneous passage and its
selection from the full triangular iteration.

Section~\ref{sec:setup} states the result and analytical basis.
Section~\ref{sec:graded} proves a two-parameter pre-exit estimate without
ordering the scales and establishes full triangular ancient uniqueness.
Section~\ref{sec:reference} constructs the positive reference.
Sections~\ref{sec:calibration}
and~\ref{sec:limit} calibrate both faces and complete the discrete limit.

\section{Setup and the balanced limit}\label{sec:setup}

Let $J_k$ be the nilpotent Jordan block whose first superdiagonal entries
are one. Fix $p,q,r\geq1$, put $n=p+q+r$, and let $E_{ij}$ denote the
$n$-by-$n$ unit matrix. Write $e_1=E_{p,p+1}$ and
$e_2=E_{p+q,p+q+1}$. For fixed $a,b,\alpha,\beta>0$ set
\begin{equation}\label{eq:initial}
 T_0(\eps)=I+N_0(\eps),\qquad
 N_0=J_p\oplus J_q\oplus J_r+a\eps^\alpha e_1+b\eps^\beta e_2.
\end{equation}
All limits below take $\eps\downarrow0$. Define
\begin{equation}\label{eq:rates}
 \gamma_1=\frac{p+q}{4},\quad \gamma_2=\frac{q+r}{4},\quad
 \gamma_o=\frac{p+r}{4},\quad g=\min(\gamma_1,\gamma_2),\quad
 \eta_o=\gamma_1+\gamma_2-\gamma_o=\frac q2>0.
\end{equation}
The balance assumption is the fixed equality
\begin{equation}\label{eq:balance}
 \kappa=\frac{\alpha}{\gamma_1}=\frac{\beta}{\gamma_2}.
\end{equation}

We specify the moving triangular gauge. With $T_m=I+N_m$, let $R_m$ be
upper triangular with positive diagonal and $R_m^\top R_m=|T_m|$, and put
\begin{equation}\label{eq:gauge}
 T_{m+1}=R_mT_mR_m^{-1}.
\end{equation}
These matrices remain upper unipotent. Polar decomposition gives
$R_m=Q_m|T_m|^{1/2}$ with $Q_m$ orthogonal, so this update is an orthogonal
conjugate of $\Delta(T_m)$. Orthogonal covariance implies that $T_m$ is
unitarily equivalent to the ordinary iterate $\Delta^m(T_0)$.

For real strictly upper triangular matrices put
\begin{equation}\label{eq:field}
 C(Z)=Z^\top Z-ZZ^\top,\quad
 F(Y)=\frac18[\up(C(Y)),Y],\quad G(Z)=\frac Z2+F(Z),
\end{equation}
where $\up$ retains the strict upper triangle and half the diagonal.
The physical cubic equation is $Y'=F(Y)$; its rescaling
$Z(\tau)=e^{\tau/2}Y(e^\tau-1)$ solves $Z'=G(Z)$.
Use Frobenius norms throughout unless indicated otherwise. Define
\[
 W_k=2\sum_{i=1}^{k-1}\sqrt{i(k-i)}E_{i,i+1},\quad W_1=0,\qquad
 P=W_p\oplus W_q\oplus W_r,
\]
and
\begin{equation}\label{eq:constants}
 C_{u,v}=[2^{u+v-2}(u-1)!(v-1)!]^{-1/2},\qquad
 A_1=aC_{p,q},\quad A_2=bC_{q,r}.
\end{equation}
The unit matrices in $W_k$ have the indicated local block size.

\begin{theorem}[Balanced simultaneous passage]\label{thm:main}
Under \eqref{eq:initial}--\eqref{eq:balance}, there is a unique positive
bidiagonal global solution $Z_{A_1,A_2}(\theta)$ of $Z'=G(Z)$ whose internal
first links tend to those of $P$ as $\theta\to-\infty$ and whose two cut
links satisfy
\begin{equation}\label{eq:entrances}
 e^{-\gamma_1\theta}Z_{p,p+1}(\theta)\to A_1,\qquad
 e^{-\gamma_2\theta}Z_{p+q,p+q+1}(\theta)\to A_2.
\end{equation}
Positive bidiagonal means that all first links are positive and all higher
entries vanish. The solution tends to $W_n$ as $\theta\to+\infty$.
For every compact $K\subset(0,\infty)$, with
$m=m_\eps(x)=\lfloor x\eps^{-\kappa}\rfloor$,
\begin{equation}\label{eq:joint}
 \sup_{x\in K}\norm{\sqrt m\,N_m(\eps)-Z_{A_1,A_2}(\log x)}\longrightarrow0.
\end{equation}
Consequently, uniformly on $K$,
\begin{equation}\label{eq:ordinary}
 m\norm{\Delta^m(T_0(\eps))-I}^2\longrightarrow
              \norm{Z_{A_1,A_2}(\log x)}^2.
\end{equation}
After time translation the references retain the single shape parameter
$\rho=A_2/A_1^{\gamma_2/\gamma_1}$.
\end{theorem}

The matrix limit is in \eqref{eq:gauge}; \eqref{eq:ordinary} is unitary invariant.
All dimensions, coefficients and powers are fixed. There is no assertion
uniform in these parameters, no shrinking-gap transition and no quantitative
convergence rate. The reference conditions \eqref{eq:entrances} are limit-only
conditions in the positive bidiagonal class. Full triangular identification
will require, and prove for the actual family, stronger blockwise bounds.

\begin{proposition}[Analytical basis]\label{prop:basis}
The following results from \cite{OneLink,Separated} apply at fixed dimension.
For a real strictly upper triangular physical cubic solution with positive
first links in a size-$k$ block, its rescaling tends to $W_k$ at every
logarithmic exponential rate strictly below one. At $P$, the differential
of $G$ preserves the internal and three rectangular block spaces and is
self-adjoint on them. Its internal spectrum is at most $-1$; the rectangular
top eigenvalues are $\gamma_1,\gamma_2,\gamma_o$, simple, with a gap at least
$1/2$ to the other eigenvalues in each rectangle. The adjacent unit vectors
$e_j$ are their respective top modes.

For a bounded family of real upper unipotent initial matrices there are
$M_0,C$, depending only on dimension and a bound on initial energy, such that
the cubic solution $Y(0)=N_M$ obeys, for $M\geq M_0$,
\begin{equation}\label{eq:transfer}
 \norm{N_{M+k}-Y(k)}\leq\frac C{\sqrt{M+1}}\norm{Y(k)},\quad k\geq0,
 \qquad \norm{Y(t)}^2\leq\frac C{M+t+1},\quad t\geq0.
\end{equation}
Both sides use the same positive-diagonal triangular gauge.
\end{proposition}

We recall the basis precisely to separate its reuse from the new simultaneous
identification. The source proofs are included in the support. Isolated
convergence follows from a weighted first-link product and energy decrease
\cite[Lemma 4.1]{OneLink}. The real spectral calculation is the orthogonal
ladder decomposition in \cite[Lemma 4.2]{OneLink}; block multiplication makes
each rectangle independent of the third disconnected block. Its top and
gap do not say that every subordinate mode is stable.

For \eqref{eq:transfer}, \cite[Section 3]{OneLink} uses an exact
energy decrement, the polar expansion of the Cholesky conjugator and convex
gradient-flow contraction on $\mathrm U(n)\backslash\mathrm{GL}_n(\mathbb C)$.
Every constant uses dimension, an initial-energy bound or a fixed local norm
ball. The bounded-family reuse is detailed in \cite[Proposition 3.1]{Separated}.
It includes disconnected boundary matrices; no inverse weak entry, minor,
fixed orbit type or condition number of an accumulated conjugator enters.
The support's import audit traces these points, including the time-ordered
one-step propagator and near-identity Cholesky recovery. In that recovery the ratio of the upper discrete and
continuous conjugating representatives is close to the identity; Cholesky
continuity is applied to this ratio, rather than to a triangularization
of a nearly disconnected nilpotent matrix. The imported analyses, like
the present result, retain candidate assurance status.

Directly from \eqref{eq:field},
\begin{equation}\label{eq:energy}
 \frac d{dt}\norm Y^2=-\frac18\norm{C(Y)}^2,\qquad
 \frac d{d\tau}\norm Z^2=\norm Z^2-\frac18\norm{C(Z)}^2.
\end{equation}
On the unit sphere of strictly upper triangular matrices, $\norm{C(Z)}$
has a positive minimum: a normal nilpotent matrix is zero. Homogeneity
therefore gives $\norm{C(Z)}\geq c_n\norm Z^2$. Equation~\eqref{eq:energy}
gives global forward existence and a uniform rescaled bound for bounded
initial families. The exact first-link equation is
\begin{equation}\label{eq:firstlink}
 \ell_i'=\ell_i\left(\frac12+
               \frac{C(Z)_{ii}-C(Z)_{i+1,i+1}}{16}\right),
 \qquad \ell_i=Z_{i,i+1},
\end{equation}
so positive first links persist on finite intervals.

\section{Two-entrance control in the full triangular space}\label{sec:graded}

We first keep the two weak entries $\delta_1,\delta_2$ independent.
Fix a discrete prefix length $M$ and start the cubic equation at
$Y_\delta(0)=N_M(\delta_1,\delta_2)$. Write its rescaling as $Z_\delta$,
and put $Z_0=Z_{(0,0)}$. The disconnected background tends exponentially
to $P$, by Proposition~\ref{prop:basis}. Decompose $Z_\delta-Z_0$ into
the internal blocks $D$, adjacent rectangles $X_1,X_2$ and outer rectangle
$X_o=X_{13}$. Set $\zeta=\norm D$, $x_j=\norm{X_j}$ and $x_o=\norm{X_o}$.
Constants in this section may depend on $M$; they do not depend on the
length of the passage or on the small entries. The prefix, parity and
closed bootstrap below reuse the independent-parameter part of
\cite[Section 5, proof of Lemma 5.1]{Separated}, before its strict-order
specialization. That specialization is not invoked at balance; the
full ancient uniqueness and simultaneous identification are proved here.

\subsection{Parity and remainders}
Every finite triangular prefix is real analytic in $(\delta_1,\delta_2)$:
the positive matrix roots and positive-diagonal Cholesky factor are analytic
on the positive definite cone. Conjugation by
$\diag(-I_p,I_q,I_r)$ flips only $\delta_1$, and conjugation by
$\diag(I_p,I_q,-I_r)$ flips only $\delta_2$. Both dynamics commute with
these signs. Thus $D,X_1,X_2,X_o$ have respective parity characters
$(0,0),(1,0),(0,1),(1,1)$. If $V_j$ is the corresponding first variational
solution at $Z_0$, some $c\geq1$ gives
\begin{align}\label{eq:prefix}
 \zeta(0)&\leq c(\delta_1^2+\delta_2^2),&
 x_j(0)&\leq c\abs{\delta_j},&x_o(0)&\leq c\abs{\delta_1\delta_2},\\
 \norm{X_j(0)-\delta_jV_j(0)}&\leq
          c\abs{\delta_j}(\delta_1^2+\delta_2^2).\notag
\end{align}
Analyticity is asserted in the independent entries, not in the possibly
fractional-power parameter $\eps$.

At a block diagonal $Q$, let
$dC_Q(V)=Q^\top V+V^\top Q-QV^\top-VQ^\top$. Direct expansion gives
\begin{align}\label{eq:derivative}
 DG(Q)V&=\tfrac12V+\tfrac18\bigl([\up C(Q),V]+[\up(dC_Q(V)),Q]\bigr),\\
 R_Q(V)&:=G(Q+V)-G(Q)-DG(Q)V\notag\\
 &=\tfrac18\bigl([\up(dC_Q(V)),V]+[\up C(V),Q]+[\up C(V),V]\bigr).\notag
\end{align}
The derivative preserves each of the four block spaces. In a fixed tube
of radius at most one around the compact background, the quadratic and
cubic terms satisfy
\begin{align}\label{eq:remainder}
 \norm{R_D}&\leq C(\zeta^2+x_1^2+x_2^2+x_o^2),\notag\\
 \norm{R_1}&\leq C\bigl[(\zeta+x_1^2+x_2^2+x_o^2)x_1+x_2x_o\bigr],\\
 \norm{R_2}&\leq C\bigl[(\zeta+x_1^2+x_2^2+x_o^2)x_2+x_1x_o\bigr],\notag\\
 \norm{R_o}&\leq C\bigl[(\zeta+x_1^2+x_2^2+x_o^2)x_o+x_1x_2\bigr].\notag
\end{align}
Here and below a block subscript on $R$ means its projection. To verify
the allowed orders, the internal types are $D^2,D^3,X_j^2,DX_j^2$
($j=1,2,o$), and $X_1X_2X_o$. The types for $R_1$ are
$DX_1,X_2X_o,D^2X_1,DX_2X_o,X_1^3,X_1X_2^2,X_1X_o^2$;
those for $R_2$ exchange 1 and 2. The outer types are
$DX_o,X_1X_2,D^2X_o,DX_1X_2,X_o^3,X_oX_1^2,X_oX_2^2$.
These are norm orders with all permitted matrix orders, transposes and
background factors; no commutativity is asserted. They follow either by
expanding \eqref{eq:derivative} or by its two sign characters.

The limiting internal derivative is self-adjoint with spectrum at most
$-1$, and each limiting rectangle has maximal eigenvalue $\gamma_j$.
The invariant restrictions along $Z_0$ differ from these limits by an
integrable exponentially decaying term. Duhamel's formula and Gronwall,
after factoring out the limiting exponential, therefore give, for
$\tau\geq s\geq0$, fixed $K_{\mathrm p}\geq1$ and $\sigma=1/2$,
\begin{equation}\label{eq:propagators}
 \norm{U_D(\tau,s)}\leq K_{\mathrm p}e^{-\sigma(\tau-s)},\qquad
 \norm{U_j(\tau,s)}\leq K_{\mathrm p}e^{\gamma_j(\tau-s)},\quad j=1,2,o.
\end{equation}
This argument uses the time-ordered propagator; it does not assume that
the instantaneous derivatives commute or are self-adjoint.

\begin{lemma}[Uniform graded passage]\label{lem:graded}
For fixed $M$, there are $\eta,L,H,J,C_v>0$ such that, with
$h_j(\tau)=\delta_je^{\gamma_j\tau}$ and $s_2=h_1^2+h_2^2$,
the trajectories above satisfy
\begin{equation}\label{eq:graded}
 x_j\leq Lh_j,\qquad \zeta\leq Hs_2,\qquad x_o\leq Jh_1h_2,
 \qquad \norm{X_j-\delta_jV_j}\leq C_vh_js_2
\end{equation}
throughout $\tau\geq0$ with $\max(h_1,h_2)\leq\eta$, for positive
$\delta_1,\delta_2$. The same statement applies to the constant background
$P$ and initial family $P+\delta_1e_1+\delta_2e_2$, with constants
independent of a later chosen past cutoff.
\end{lemma}
\begin{proof}
Increase $C,c$ if necessary and choose
\[
 L=2K_{\mathrm p}c+1,\quad H=2K_{\mathrm p}c+2K_{\mathrm p}CL^2/\sigma+1,\quad
 J=2K_{\mathrm p}c+2K_{\mathrm p}CL^2/\eta_o+1,\quad S_b=H+L^2+1.
\]
Choose $\eta$ inside the analytic prefix and tube radii so that
\begin{align*}
 J^2\eta^2&\leq1,&2L\eta+2H\eta^2+J\eta^2&<\rho_0,\\
 (K_{\mathrm p}C/\sigma)(2H^2+J^2)\eta^2&\leq H/4,&
 (2K_{\mathrm p}C S_b J/\eta_o)\eta^2&\leq J/4,\\
 K_{\mathrm p}C(S_b+J)\eta^2\bigl[(2\gamma_1)^{-1}+(2\gamma_2)^{-1}\bigr]&\leq1/4.
\end{align*}
Here $\rho_0$ is a fixed admissible tube radius. All constants precede
$\eta$ in this choice and $\eta_o=q/2>0$.
Under provisional first three bounds of \eqref{eq:graded},
$\zeta+x_1^2+x_2^2+x_o^2\leq S_b s_2$. The right sides in
\eqref{eq:remainder} are bounded respectively by
\[
 C[L^2+(2H^2+J^2)\eta^2]s_2,\quad
 CL(S_b+J)h_js_2,\quad C[L^2+2S_b J\eta^2]h_1h_2.
\]
Variation of constants uses
\begin{align*}
 \int_0^\tau e^{-\sigma(\tau-s)}h_j(s)^2\,ds&\leq h_j(\tau)^2/\sigma,\\
 \int_0^\tau e^{\gamma_o(\tau-s)}h_1(s)h_2(s)\,ds
      &\leq h_1(\tau)h_2(\tau)/\eta_o,\\
 \int_0^\tau e^{\gamma_j(\tau-s)}h_j(s)h_k(s)^2\,ds
      &\leq h_j(\tau)h_k(\tau)^2/(2\gamma_k).
\end{align*}
The initial weighted ratios contribute at most $K_{\mathrm p}c$. The choices above
strictly improve each provisional bound to less than three quarters of
its right side. The initial estimates have strict slack, so a first-exit
argument proves them throughout the stated interval. Subtract
$\delta_jV_j$ from the adjacent equation. Its initial remainder is
\eqref{eq:prefix} and its forcing is $R_j$, hence the last estimate holds
with, for example,
$C_v=K_{\mathrm p}c+K_{\mathrm p}CL(S_b+J)\max_k(2\gamma_k)^{-1}$.
For constant background $P$, take $K_{\mathrm p}=1$ and
$V_j=e^{\gamma_j\tau}e_j$; the internal and outer initial errors vanish.
Empty internal spaces have zero norm, so this includes singleton blocks.
\end{proof}

\subsection{Uniqueness with the outer grade retained}
Put $w_j(\theta)=e^{\gamma_j\theta}$,
$w=e^{2g\theta}$ and $w_o=w_1w_2$.
\begin{lemma}[Graded ancient uniqueness]\label{lem:ancient}
There is at most one full triangular ancient solution with prescribed
$A_1,A_2>0$ and, as $\theta\to-\infty$,
\begin{equation}\label{eq:ancientclass}
 D=O(w),\quad X_o=O(w_o),\quad
 X_j=A_jw_je_j+o(w_j),\quad j=1,2,
\end{equation}
where now the decomposition is relative to $P$.
\end{lemma}
\begin{proof}
For two such solutions use $\mathfrak d$ for differences. On a sufficiently
negative half-line both solutions have a common finite bound in the
indicated weighted norms. Fix that half-line and its common bound once;
the same bound remains valid on every shorter negative half-line. Thus
$C_B$ and the constants derived from it stay fixed while $S$ increases.
The polynomial orders listed above, by the
multilinear mean-value formula, give a constant $C_B$ such that
\begin{align*}
 \norm{\mathfrak d R_D}&\leq C_B[w\norm{\mathfrak d D}
   +w_1\norm{\mathfrak d X_1}+w_2\norm{\mathfrak d X_2}+w_o\norm{\mathfrak d X_o}],\\
 \norm{\mathfrak d R_o}&\leq C_B[w_2\norm{\mathfrak d X_1}
   +w_1\norm{\mathfrak d X_2}+w\norm{\mathfrak d X_o}+w_o\norm{\mathfrak d D}],\\
 \norm{\mathfrak d R_1}&\leq C_B[w\norm{\mathfrak d X_1}
   +w_1\norm{\mathfrak d D}+w_2\norm{\mathfrak d X_o}+w_o\norm{\mathfrak d X_2}],
\end{align*}
and the analogous bound for $\mathfrak d R_2$. These are consequences of the
actual polynomial expansion, rather than differentiation of big-$O$ bounds.

On $\theta\leq-S$, let $\mathcal H,\mathcal O,\mathcal X$ be the suprema
of $\norm{\mathfrak d D}/w$, $\norm{\mathfrak d X_o}/w_o$ and
$\norm{\mathfrak d X_1}/w_1+\norm{\mathfrak d X_2}/w_2$. They are finite.
Variation of constants can start at $-\infty$: the internal homogeneous
term vanishes by its negative rate, the outer one by
$\gamma_1+\gamma_2-\gamma_o>0$, and each adjacent term by cancellation
of the complete leading matrix in \eqref{eq:ancientclass}. In detail,
if $L_j=DG(P)$ on the $j$th adjacent rectangle, then
\[
 \norm{e^{L_j(\theta-s)}\mathfrak d X_j(s)}
 \leq e^{\gamma_j\theta}
       \bigl(e^{-\gamma_js}\norm{\mathfrak d X_j(s)}\bigr)\longrightarrow0
 \quad(s\to-\infty).
\]
The outer leading convolution is exactly
\[
 \int_{-\infty}^{\theta}e^{\gamma_o(\theta-s)}w_o(s)\,ds
       =\frac{w_o(\theta)}{\eta_o}.
\]
For $\theta\leq0$, $w_j^2\leq w$ and $w_o^2\leq w^2$.
Here the background is the constant $P$, so the internal semigroup
decays at rate $1$; the earlier rate $\sigma=1/2$ was a weakened bound
for the time-dependent background. These reductions and the limiting
self-adjoint semigroup bounds yield, enlarging a common fixed $C$,
\begin{align*}
 \mathcal H&\leq \frac C{1+2g}\mathcal X
             +\frac{Cw_S}{1+4g}(\mathcal H+\mathcal O),\\
 \mathcal O&\leq \frac C{\eta_o}\mathcal X
             +\frac{Cw_S}{\eta_o+2g}(\mathcal H+\mathcal O),\\
 \mathcal X&\leq \frac{Cw_S}{g}
                         (\mathcal X+\mathcal H+\mathcal O),
 \qquad w_S=e^{-2gS}.
\end{align*}
For example, the leading outer convolution has denominator $\eta_o$;
each adjacent convolution acquires at least $2g$ beyond its homogeneous
rate. Let
$a_0=C[(1+2g)^{-1}+\eta_o^{-1}]$,
$b_0=C[(1+4g)^{-1}+(\eta_o+2g)^{-1}]$ and $d_0=C/g$.
Choose $S$ so that $b_0w_S\leq1/2$ and
$d_0w_S(1+2a_0)<1$. Then
$\mathcal H+\mathcal O\leq2a_0\mathcal X$ and the last inequality forces
$\mathcal X=0$. All differences vanish; ordinary ODE uniqueness extends
the equality to their common interval of definition.
\end{proof}

The outer condition is essential in the full space. For three singleton
blocks, $P=0$ and $DG(0)=I/2$ on all three entries. If $Y'=F(Y)$ starts
at an arbitrary strictly upper $U$, then
$Z(\theta)=e^{\theta/2}Y(e^\theta)$ is an ancient rescaled solution with
$Z\sim e^{\theta/2}U$. Fixing only the two adjacent coefficients leaves
$U_{13}$ free. The actual family has the stronger outer grade
$O(e^{(\gamma_1+\gamma_2)\theta})$, which excludes these extra solutions.

\section{The positive reference orbit}\label{sec:reference}

\begin{lemma}\label{lem:reference}
For each $A_1,A_2>0$ the reference in Theorem~\ref{thm:main} exists,
is unique under its stated limit-only conditions, belongs to
\eqref{eq:ancientclass}, and tends to $W_n$ forward.
\end{lemma}
\begin{proof}
At time $-T$ prescribe
\[
 Z^T(-T)=P+A_1e^{-\gamma_1T}e_1+A_2e^{-\gamma_2T}e_2.
\]
The bidiagonal subspace is invariant: $C(Z)$ is diagonal there.
First-link positivity persists by \eqref{eq:firstlink}, and
\eqref{eq:energy} bounds these solutions uniformly for all $T\geq0$ and
all subsequent times. Apply Lemma~\ref{lem:graded} to constant background
$P$, with $\tau=\theta+T$ and $\delta_j=A_je^{-\gamma_jT}$.
Choose $S$ so large that $A_je^{-\gamma_jS}\leq\eta$. On $[-T,-S]$,
uniformly in $T\geq S$,
\begin{align}\label{eq:cutoff}
 \norm{D^T}&\leq H(A_1^2e^{2\gamma_1\theta}+A_2^2e^{2\gamma_2\theta}),
 &X_o^T&=0,\notag\\
 \norm{X_j^T-A_je^{\gamma_j\theta}e_j}
 &\leq C_v A_je^{\gamma_j\theta}
              (A_1^2e^{2\gamma_1\theta}+A_2^2e^{2\gamma_2\theta}).
\end{align}
The outer equality follows from actual bidiagonal invariance.
Uniform boundedness and the polynomial differential equation give compactness
on each fixed time interval. Diagonal Arzel\`a--Ascoli extraction as
$T\to\infty$, followed by passage in the integral equation, produces a
global solution. Its support is bidiagonal and \eqref{eq:cutoff} passes
to the limit for every $\theta\leq-S$. Thus it has the desired entrances
and graded bounds. The cut links are positive at sufficiently negative
times by their positive leading terms; each nonempty internal link is
positive by its positive limit in $P$. Multiplicative persistence then
makes every link positive at every finite time.

To prove uniqueness from the statement's weaker conditions alone, write
$\ell_i=Z_{i,i+1}$, $v_i=\ell_i^2/4$ and $v_0=v_n=0$. Then
\begin{equation}\label{eq:lv}
 v_i'=v_i\left(1-v_i+\frac{v_{i-1}+v_{i+1}}2\right),\qquad
 v'=\diag(v)(\boldsymbol1-\mathsf K v),
\end{equation}
where $\mathsf K=I-\tfrac12(\text{path adjacency})$. Its eigenvalues are
$1-\cos(j\pi/n)>0$, $1\leq j<n$.
For two positive solutions $v,\widetilde v$ with the stated past data,
let $\xi=\log v-\log\widetilde v$ coordinatewise. Then
\begin{equation}\label{eq:logcontraction}
 \xi'=-\mathsf K(v-\widetilde v),\qquad
 \frac d{d\theta}\frac12\xi^\top\mathsf K^{-1}\xi
 =-\sum_i(\log v_i-\log\widetilde v_i)(v_i-\widetilde v_i)\leq0.
\end{equation}
The ratio of the two coordinates tends to one at every index: internally
the common limit is positive; at a cut the common equivalent is
$(A_j^2/4)e^{2\gamma_j\theta}$. Hence $\xi\to0$ in the past.
The nonnegative quantity in \eqref{eq:logcontraction} is therefore zero
at every finite time. Positivity recovers the same $\ell_i$. No decay
rate beyond the stated limits has been assumed for the comparison solution.

For the forward endpoint put $v_i^*=i(n-i)$, so that
$\mathsf K v^*=\boldsymbol1$. The entropy
\[
 \mathcal E(v)=\sum_{i=1}^{n-1}
 [v_i-v_i^*-v_i^*\log(v_i/v_i^*)]
\]
satisfies
\[
 \mathcal E'=-(v-v^*)^\top\mathsf K(v-v^*)
       \leq-\lambda_{\min}(\mathsf K)\norm{v-v^*}^2.
\]
Each entropy sublevel is compact inside the positive orthant. On it the
derivative is bounded; square integrability and uniform continuity of
$v-v^*$ imply $v\to v^*$. Thus $Z\to W_n$.
\end{proof}

The uniqueness just proved also gives
\begin{equation}\label{eq:translation}
 Z_{A_1,A_2}(\theta+t)
 =Z_{A_1e^{\gamma_1t},\,A_2e^{\gamma_2t}}(\theta).
\end{equation}
Consequently $\rho=A_2/A_1^{\gamma_2/\gamma_1}$ is invariant under time
translation. Conversely, equal $\rho$ lets one match the first amplitude
by a translation and then matches the second. It is exactly one positive
shape parameter. No assertion about its limiting endpoints is needed.

\section{Calibration after every discrete prefix}\label{sec:calibration}

\subsection{The two exact face identities}
Consider two adjacent blocks of sizes $u,v$ with joining parameter $\delta$
and an orthogonal spectator. Apply the argument below first to $(u,v)=(p,q)$
and then to $(q,r)$. On each actual face the other joining parameter is zero;
the spectator has no effect on roots, Cholesky factors or cubic updates.
At the disconnected background, let $a_i(m)>0$ be the internal first links
and $d_m$ the joining-link derivative after $m$ discrete steps. Index the
two-block submatrix locally, and assign weights
\[
 \beta_i=i/u\quad(1\leq i<u),\qquad
 \beta_{u+j}=(v-j)/v\quad(1\leq j<v).
\]
For an upper triangular conjugator with positive diagonal, each first link
is multiplied by $R_{ii}/R_{i+1,i+1}$. At the zero bridge, its derivative
is multiplied by $R_{uu}/R_{u+1,u+1}$; derivatives of $R$ multiply a zero
background entry. Each disconnected block is upper unipotent, so its
Cholesky factor has determinant one. With $\lambda_i=\log R_{ii}$,
\begin{align*}
 \sum_{i<u}(i/u)(\lambda_i-\lambda_{i+1})&=-\lambda_u,\\
 \sum_{j<v}((v-j)/v)(\lambda_{u+j}-\lambda_{u+j+1})&=\lambda_{u+1}.
\end{align*}
The discarded terms are the zero block averages of $\log\det R$.
Since the initial internal links and $d_0$ are one, this proves
\begin{equation}\label{eq:discreteproduct}
 d_M\prod_{\mathrm{internal}}a_i(M)^{\beta_i}=1
 \quad\hbox{for every finite }M.
\end{equation}
For a singleton its Cholesky factor is one, its diagonal logarithm is zero
and its internal product is empty. Thus the same formulas include $u=1$
or $v=1$.

Start the physical cubic flow at this exact prefix. Its disconnected internal
links $a_i^f(t)$ and joining-link first variation $d^f(t)$ satisfy the
differential version of the same identity:
\begin{equation}\label{eq:continuousproduct}
 d^f(t)\prod_{\mathrm{internal}}a_i^f(t)^{\beta_i}=1.
\end{equation}
Indeed the diagonal generator is $C(Y)_{ii}/16$, whose trace vanishes
on each disconnected block, and \eqref{eq:discreteproduct} gives the initial
value. The imported isolated-block limit gives
$a_i^f(t)\sim w_i/\sqrt{t+1}$, where $w_i$ are the first links of
$W_u\oplus W_v$. Since
\[
 \sum\beta_i=(u+v-2)/2=2\gamma_{u,v}-1,
 \qquad \gamma_{u,v}=(u+v)/4,
\]
the rescaled joining derivative $b(\tau)=e^{\tau/2}d^f(e^\tau-1)$ obeys
\begin{equation}\label{eq:scalarcal}
 e^{-\gamma_{u,v}\tau}b(\tau)\longrightarrow
 \prod_{\mathrm{internal}}w_i^{-\beta_i}=C_{u,v}.
\end{equation}
For a block of size $k$, symmetry of $w_i=2\sqrt{i(k-i)}$ gives
\[
 \prod_{i<k}w_i^{i/k}=
 \prod_{i<k}w_i^{(k-i)/k}=[2^{k-1}(k-1)!]^{1/2}.
\]
Its two-block reciprocal is precisely \eqref{eq:constants}. Empty products
are one. In particular there is no surviving prefix factor or time shift.

\subsection{The complete rectangular variations}
Scalar calibration alone would not identify a full triangular limit.
On the $j$th adjacent rectangle let $L_j(\tau)=DG(Z_0(\tau))$,
$L_j^\infty=DG(P)$, and let $\ell_j$ extract the joining entry.
Put $\Pi_j=I-e_j\ell_j$. Differentiating \eqref{eq:firstlink} at the
zero bridge gives
\[
 \ell_j L_j(\tau)=c_j(\tau)\ell_j,
 \qquad c_j(\tau)=\gamma_j+O(e^{-d\tau})
\]
for some $d>0$. Thus $\ker\ell_j$ is invariant under every instantaneous
derivative. If $V_j=b_je_j+v_j^\perp$, then
\[
 (v_j^\perp)'=L_{j,\ker\ell_j}(\tau)v_j^\perp
              +b_j\Pi_j(L_j(\tau)-L_j^\infty)e_j.
\]
Self-adjointness of the limiting restriction makes $\Pi_j$ the complementary
spectral projection. The limiting complementary top is at most
$\gamma_j-1/2$. For any $0<\mu<1/2$ the complementary propagator is bounded
by $K_\mu e^{(\gamma_j-\mu)(\tau-s)}$. Equation~\eqref{eq:scalarcal}
therefore yields
\[
 e^{-\gamma_j\tau}\norm{v_j^\perp(\tau)}
 \leq Ce^{-\mu\tau}
       +C\int_0^\tau e^{-\mu(\tau-s)}e^{-ds}\,ds.
\]
For $0<\nu<\min(d,1/2)$ choose $\nu<\mu<1/2$; the right side is
$O(e^{-\nu\tau})$, including a possible resonant convolution.
We have thus proved the full matrix limits, for every fixed $M$,
\begin{equation}\label{eq:fullcal}
 e^{-\gamma_1\tau}V_1(\tau)\to C_{p,q}e_1,\qquad
 e^{-\gamma_2\tau}V_2(\tau)\to C_{q,r}e_2.
\end{equation}
The coefficients are the same for every $M$. This controls the subordinate
positive modes without calling them stable.

\section{Identification and transfer to the iteration}\label{sec:limit}

Fix $M$ and use the cubic solution starting at the actual $N_M(\eps)$.
Let $T_\eps=\kappa\log(1/\eps)$. The energy bound makes
$Z_\eps(T_\eps+\theta)$ and its derivative uniformly bounded on every
fixed compact $\theta$ interval. Diagonal compactness extracts, from
every sequence $\eps\downarrow0$, a locally uniform limit $Z_\infty$
on all of $\R$, solving $Z'=G(Z)$.

Choose $S$ large enough for Lemma~\ref{lem:graded}. The weight identities
are exact:
\begin{equation}\label{eq:weightidentity}
 h_1(T_\eps+\theta)=ae^{\gamma_1\theta},\qquad
 h_2(T_\eps+\theta)=be^{\gamma_2\theta}.
\end{equation}
For each fixed $\theta\leq-S$, pass \eqref{eq:graded} and
\eqref{eq:fullcal} to the limit. The disconnected background tends to $P$.
Since $Z_0$ is block diagonal, the $X$-blocks are unchanged by switching
backgrounds, while the internal difference changes by $Z_0-P\to0$.
The resulting inequalities, valid at every such $\theta$, are
\begin{align}\label{eq:limitgrades}
 \norm{D_\infty}&\leq H(a^2e^{2\gamma_1\theta}+b^2e^{2\gamma_2\theta}),
 &\norm{X_{o,\infty}}&\leq Jab e^{(\gamma_1+\gamma_2)\theta},\notag\\
 \norm{X_{1,\infty}-A_1e^{\gamma_1\theta}e_1}
 &\leq C_v a e^{\gamma_1\theta}
           (a^2e^{2\gamma_1\theta}+b^2e^{2\gamma_2\theta}),\notag\\
 \norm{X_{2,\infty}-A_2e^{\gamma_2\theta}e_2}
 &\leq C_v b e^{\gamma_2\theta}
           (a^2e^{2\gamma_1\theta}+b^2e^{2\gamma_2\theta}).
\end{align}
The $\eps$ limit here is taken at fixed $\theta$; only afterwards is
$\theta\to-\infty$ considered. These bounds put $Z_\infty$ in
\eqref{eq:ancientclass}. The reference constructed in
Lemma~\ref{lem:reference} has the same data and class, so
Lemma~\ref{lem:ancient} identifies every extracted limit with it.
Local compactness then proves convergence of the whole family:
\begin{equation}\label{eq:cubiclimit}
 Z_\eps(T_\eps+\theta)\longrightarrow Z_{A_1,A_2}(\theta)
 \quad\hbox{locally uniformly on }\R.
\end{equation}
The profile is independent of $M$ by \eqref{eq:fullcal}, although passage
constants and the admissible negative half-line may depend on $M$.

To transfer this to discrete time, fix $M\geq M_0$ in
Proposition~\ref{prop:basis}. For $m=\lfloor x\eps^{-\kappa}\rfloor$
put $k=m-M$. Uniformly on a compact $K\subset(0,\infty)$,
\[
 \theta_{M,\eps}(x)=\log(k+1)-T_\eps
       =\log((m-M+1)\eps^\kappa)\longrightarrow\log x,
 \qquad \sqrt{m/(k+1)}\longrightarrow1.
\]
Indeed $\abs{(m-M+1)\eps^\kappa-x}\leq(M+1)\eps^\kappa$.
Equation~\eqref{eq:cubiclimit} and uniform continuity on a slightly larger
compact interval give
\begin{equation}\label{eq:physicalcubiclimit}
 \sqrt m\,Y_{M,\eps}(m-M)\longrightarrow Z_{A_1,A_2}(\log x)
 \quad\hbox{uniformly on }K.
\end{equation}
The initial family has a uniform dimension and energy bound. Thus the
constant in \eqref{eq:transfer} is independent of $\eps$ and $M\geq M_0$,
and
\[
 \sqrt m\,\norm{N_m(\eps)-Y_{M,\eps}(m-M)}
 \leq\frac C{\sqrt{M+1}}\sqrt m\,\norm{Y_{M,\eps}(m-M)}
 \leq\frac{C'}{\sqrt{M+1}}.
\]
First take $\eps\downarrow0$ at this fixed $M$ in
\eqref{eq:physicalcubiclimit}; then
\[
 \limsup_{\eps\downarrow0}\sup_{x\in K}
 \norm{\sqrt m\,N_m(\eps)-Z_{A_1,A_2}(\log x)}
 \leq C'/\sqrt{M+1}.
\]
Only now let $M\to\infty$. This proves \eqref{eq:joint}. No burn-in
depending on $\eps$ is selected. Uniform convergence of squared norms
follows from boundedness on $K$, and orthogonal equivalence in
\eqref{eq:gauge} proves \eqref{eq:ordinary}. Together with
Lemma~\ref{lem:reference} and \eqref{eq:translation}, this completes the
candidate argument for Theorem~\ref{thm:main}.

\section{Two checks on the formulation}\label{sec:examples}

For $(p,q,r)=(2,1,2)$ and $\alpha=\beta=1$, balance gives
$\gamma_1=\gamma_2=3/4$ and $\kappa=4/3$, while $\gamma_o=1$.
The entrances are $A_1=a/\sqrt2$ and $A_2=b/\sqrt2$. The past internal
links are $(2,0,0,2)$ and the future links of $W_5$ are
$(4,2\sqrt6,2\sqrt6,4)$, with respective squared norms $8$ and $80$.
The full outer spectrum is $1,1/2,-1/2,-1$: its joining vector
$E_{24}$ has eigenvalue $1$, $E_{15}$ has eigenvalue $-1$, and
$E_{14}\pm E_{25}$ have eigenvalues $\pm1/2$. Thus a subordinate outer
mode also grows, and both growing modes are controlled by the product grade.
The outer linear growth is faster than either adjacent growth, so a
single-fastest-mode passage argument does not apply directly. Its actual
quadratic seed is controlled instead by the product gap
$\eta_o=1/2$ in Lemma~\ref{lem:graded}. In particular the homogeneous
outer seed at the translated time has order
$\eps^2e^{T_\eps}=\eps^{2/3}\to0$.

For three singleton blocks, balance means $\alpha=\beta$ and
$\kappa=2\alpha$. If also $a=b$, then $C_{1,1}=1$, the two reference
links coincide, and the reduced equation has the explicit solution
\[
 \ell_1(\theta)=\ell_2(\theta)
   =\frac{ae^{\theta/2}}{\sqrt{1+a^2e^\theta/8}}.
\]
It has entrance coefficient $a$ and endpoint $2\sqrt2$ in both links,
so the final squared norm is $16$. These are algebraic checks of the
normalization and scope, not a numerical premise for the theorem.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\subsection{Scope and further directions}
The result concerns exactly three fixed real Jordan blocks joined by two
positive power-law links with the equality \eqref{eq:balance}. It is a
simultaneous passage with a retained shape parameter, rather than an
iteration of separated one-link passages. The balanced boundary is outside
the fixed strict-order theorem of \cite{Separated}. Uniform transition as
a separation gap tends to zero, varying dimensions or coefficients,
complex phases, more blocks and quantitative error rates are further
questions. They are not consequences claimed here.

\subsection{Research standard, claim status and verification}
The governing standard is AIM-R v2.6 Accepted \cite{AIMR}.
Theorem~\ref{thm:main}, including its identification and discrete transfer,
is a candidate analytical result. Sections~\ref{sec:graded}--\ref{sec:limit}
give the complete proposed new argument; Proposition~\ref{prop:basis}
names the imported convergence, spectrum and uniform comparison.
Their exact source proofs and a hypothesis-and-constant audit are included
in the support. These parent results also retain candidate status.
Standard matrix analysis, real ODE theory and the geometric contraction
underlying the comparison are part of the analytical trust base.
No proof-assistant formalization is claimed.

Substantive ChatGPT and Claude reviews of the preceding revisions found
no required mathematical correction. A separate fresh-context ChatGPT
assessment recovered the load-bearing exposition without code and reported
no blocking defect. The support records their exact coverage, accepted
background, exposure limits and the affected checks for this revision.
These AI assessments do not meet the established-status threshold.
Prior reviews of the two earlier papers are recorded separately.

\subsection{AI assistance and actual human examination}
OpenAI Codex/ChatGPT provided substantive assistance in developing the
argument, checking its interfaces, preparing the code and writing the
manuscript. ChatGPT (OpenAI) and Claude (Anthropic) provided adversarial
AI review of the manuscript; a separate fresh-context ChatGPT assessment
examined its exposition.
These reviews are distinct from the preparing system's participating checks.
Robert Barritz directed the scope and commissioned the investigation and
checks, and is responsible for any release and subsequent corrections.
No human mathematical examination of this new manuscript is recorded or
claimed. The support distinguishes the actual review scopes, accepted
background and subsequent editorial changes, without implying that the
reviewers examined this successor's exact PDF bytes.

\subsection{Tools, arithmetic and resources}
The proof is analytical and requires no large computation. Python 3 with
the standard library checks a finite list of parity-compatible quadratic
and cubic norm orders and the corresponding exponent inequalities using
integer and rational arithmetic. Its 30 orders and 56 derivative weights
check bookkeeping in Section~\ref{sec:graded}; they do not verify the
whole proof, the matrix coefficients, the imported geometry or the ODE
limits. The two examples above are derived directly from the equations.
LaTeX with pdfLaTeX produces the paper. No specialized hardware is needed
to build the source or rerun these small checks.

\subsection{Reproducibility and support}
The matching archive is
\texttt{ALUTHGE\_BALANCED\_MERGERS\_SUPPORT\_VERSION\_1.zip}.
Its \texttt{README.md} identifies the identical paper, editable sources,
imported proof texts, claim map, finite checks and verification report.
The latter separates analytical inspection, diagnostic reproduction and
recorded review scopes. Every support archive includes the complete
\texttt{sources/} tree. The optional, separately distributed source-only
archive is \path{ALUTHGE_BALANCED_MERGERS_EDITABLE_SOURCES_VERSION_1.zip};
it need not be attached separately to a review packet.
This is Preprint Version 1, prepared for repository deposition. The edition
date is 29 October 2026; the actual repository publication date is recorded
separately when publication occurs.

\subsection{Reuse and declarations}
Original material is offered under the CC0 1.0 dedication
(\url{https://creativecommons.org/publicdomain/zero/1.0/}).
Third-party works retain their own rights and are identified by citation.

\subsection{Corrections}
Send a precise claim, location and supporting calculation through
\url{https://tally.so/r/XxVr7O}. Robert Barritz is responsible for receiving
and assessing corrections. A material correction will be recorded with an
identified successor edition and an explanation of its mathematical effect;
reviewed editions and published predecessors will be preserved.

\end{document}